\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=28mm,vmargin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}\newtheorem{example}[theorem]{Example}
\newcommand{\PL}{\mathrm{PL}}
\newcommand{\Def}{\mathrm{def}}

\title{Definable and PL concordance groups of compact PL manifolds are weakly equivalent over real closed fields}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\ Claude Opus~5.5 (Anthropic) at effort max\\ Gemini~4 Neon (Google) at extra high effort}
\date{December 2026}
\hypersetup{pdftitle={Definable and PL concordance groups of compact PL manifolds are weakly equivalent over real closed fields},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic) at effort max; Gemini 4 Neon (Google) at extra high effort}}
\begin{document}\maketitle
\begin{abstract}
Fix an o-minimal expansion of a real closed field and a compact PL manifold $B$, possibly with boundary. We prove that the inclusion of the simplicial group of jointly PL concordances of $B$ into that of continuous definable concordances is a weak equivalence; here a family is a homeomorphism of $B\times[0,1]$ over the parameter simplex that fixes $B\times0\cup\partial B\times[0,1]$ pointwise and preserves $B\times1$. Extension of the real closed field induces weak equivalences of the PL and of the semialgebraic concordance groups. Over a non-Archimedean real closed field, linear subdivisions of the original parameters do not suffice for the proof: a based nullhomotopic semialgebraic family of concordances of a point, parametrized by a triangle, oscillates by at least $1/16$ on some simplex of every linear triangulation of the triangle.
\end{abstract}
\section{Families with a fixed projection}
In the Additif to \emph{Esquisse d'un programme}, Grothendieck compares a boundary with the conical point obtained by collapsing it \cite[parts I--II]{Gro}. A change of parametrization of a collar is a concordance of its bottom, and it matters which maps count as a family. A concordance comparison for families must preserve the projection to the parameter simplex. Joint PL dependence is stronger than having a PL spatial homeomorphism at each parameter, and triangulating the total space alone may move the projection. We prove the comparison with that projection fixed and with the spatial side of a manifold with boundary fixed pointwise. Quantitative regularization is supplied by the companion paper \cite[Theorems~1.1, 3.1 and 4.1]{metric}. Its Theorem~1.4 gives a based semialgebraic family over the real field for which no homeomorphism of the parameter square makes the graph family Hausdorff-Lipschitz. Our proof therefore precomposes with a selfmap of the parameter cube that fixes its boundary but need not be injective (Lemma~\ref{lem-standard-regularization}).

Fix an o-minimal expansion of a real closed field $R$. Definable maps may use parameters in this structure. Compact means closed and bounded definable in a finite affine realization. Let $B$ be a compact finite PL manifold, possibly disconnected or with boundary, and $I=[0,1]_R$. Set $N=B\times I$ and $D=(B\times0)\cup(\partial B\times I)$. A $q$-simplex of $P_{\Def}(B)$ is a definable homeomorphism of $N\times\Delta^q_R$ over $\Delta^q_R$, fixing $D\times\Delta^q_R$ pointwise and carrying the upper end to itself. Restriction along the affine simplex maps gives a simplicial group. Use the same definition with the total homeomorphism PL for $P_{\PL}(B)$. Realization and weak equivalence refer to ordinary simplicial sets.
\begin{theorem}[Concordance comparison]\label{thm-def-pl-comparison}
The inclusion $P_{\PL}(B)\to P_{\Def}(B)$ is a weak equivalence. If $R\subset R'$ are real closed fields and $B$ is defined over $R$, extension of coefficients gives weak equivalences of PL concordance groups and of semialgebraic concordance groups. In particular the groups for a finite abstract PL model compare over any two real closed fields by a zigzag through the real algebraic numbers.
\end{theorem}
For semialgebraic coefficient extension the conclusion also follows from the elementary-extension theorem of the companion paper \cite[Corollary~8.3]{metric}; here it follows from the comparison with PL families in the same commutative square. For instance, the theorem identifies all homotopy groups of semialgebraic concordances of the six-torus with the PL groups, over non-Archimedean fields as well as over $\mathbb R$. The comparison concerns simplicial families over these fields. Ordinary TOP concordances of a real manifold involve arbitrary homeomorphisms; a comparison with them in low dimensions is a different question.

Shiota's marked Hauptvermutung \cite[Theorem~2.1, p.~5]{Shiota} gives a PL homeomorphism between definably homeomorphic compact polyhedra with finitely many marked subpolyhedra. His scalar triangulation theorem and its uniqueness complement \cite[Theorem~2.2, pp.~6--7]{Shiota} supply an isotopy respecting one scalar function and specified subsets. Our parameter is an entire simplex, and its original projection is prescribed. Mn\"ev's prismatic PL theory \cite[Propositions~4--5 and Lemma~3, pp.~21--27; Lemma~8, pp.~67--68; Proposition~57, pp.~89--90]{Mnev} supplies the product-cell extension and small-ball separation methods. We use Hudson's fragmentation functions as presented there \cite[\S12, pp.~84--86]{Mnev}, together with a finite marked form of the separation construction, for a definable family. The marks include the intersection of the spatial side and an end.

\section{Proof overview}
There are two extension problems. To represent a definable homotopy class, one must join a definable cube, based on its boundary, to a PL cube through concordances. For injectivity one only needs to fill a specified PL boundary whenever it has a definable filling. For a uniformly Lipschitz parameter family, functions subordinate to sufficiently small spatial stars split its evolution into short time intervals. A fixed-point equation performs this splitting while keeping the parameter projection fixed. On each closed simplex the inverse maps then vary only in at most one small star per parameter coordinate. We surround these stars by disjoint balls, nested in the correct direction on the faces. Inside each ball the preimages of the ball and its marked sectors are constant as sets. Outside, every point has constant inverse image. This gives a finite collection of spatial cells to which ordinary marked Hauptvermutung may be applied. Coning on the entire product cell restores the prescribed projection.

A non-Archimedean field may contain a Lipschitz constant larger than any ordinary integer, so a finite mesh cannot be chosen against it. By factoring a family into two maps and making a relative change of its parameter, we first obtain ordinary integer bounds. A specified PL boundary can have an infinite slope; a separate PL change-of-coefficients argument puts a based boundary representative over the real algebraic numbers before the regularization.

\section{Changing the real closed field}
We isolate an assertion that uses no o-minimal expansion.
\begin{proposition}[Extension of PL coefficients]\label{prop-pl-coefficients}
For a real closed extension $F\subset K$ and a finite polyhedron $Z$ over $F$ with finitely many subpolyhedra to be preserved pointwise or setwise, coefficient extension induces a weak equivalence of the simplicial groups of PL homeomorphisms over the parameter simplex with those markings.
\end{proposition}
The proof keeps the finite combinatorics of a triangulated family and transfers only its coordinates. Source and target are compared over the same base map; removing that base map and coning on the product cells then restores the prescribed projection.

\begin{proof}
Simplicial groups are Kan. Their homotopy groups can be computed by finite based simplices with a filling on the boundary of the next simplex \cite[Theorem~17.1 and Proposition~17.4, pp.~67--69]{May}. Equivalently use cubes and their full boundaries: triangulate them, or conjugate a simplex by a fixed PL ball identification and use a boundary collar for concatenation. The same observation applies to definable simplices and their finite pastings.

Choose over $F$ a finite triangulation of $Z$ and fixed product cells on $Z\times P$, where $P$ is a parameter cube. Given a based PL automorphism $h$ over $P_K$, triangulate the one-way chain of PL maps
\[
 Z_K\times P_K\xrightarrow{h} Z_K\times P_K\xrightarrow{\mathrm{pr}}P_K
\]
using distinct domain and range copies; refine the fixed product cells. The chain subdivision theorem is \cite[Theorems~2.14--2.15, pp.~17--19]{RS}, valid over an ordered field for finite polyhedra, as explained in \cite[\S1, Lemmas~1.1--1.2, pp.~1--5]{Shiota}. It yields a simplicial isomorphism $M\to N$ with both vertical projections simplicial to the same base $L$. Source and target subdivisions coincide on every fixed mark and the parameter boundary. For setwise marks the carrier subcomplex is retained on each side.

Keep these finite abstract complexes, projections, vertex correspondences and carriers. Existence of their vertex coordinates is first-order in ordered fields over $F$. Affine independence, meeting in the given faces, membership in fixed carriers, coverage of each fixed cell, and agreeing vertices on the pointwise-fixed sets are given by finite field formulas using barycentric coordinates. By quantifier elimination the same configuration exists over $F$, with maps $h',M',N',L'$. The matching-vertex maps $u:M\to M'$, $v:N\to N'$ cover the same PL homeomorphism $\beta:L\to L'$; these identities follow on affine simplices. Thus $h'=vhu^{-1}$. Multiplying $u,v$ by $\mathrm{id}_Z\times\beta^{-1}$ gives $u_0,v_0$ over the identity of $P_K$, preserving each original product cell. They agree on the pointwise fixed part and on $Z\times\partial P$.

Any PL map of the boundary of a convex product cell $C\times\sigma$ that preserves its faces and parameter extends over the cell by coning the boundary map to an interior point. Corresponding cone segments have the same projected point $(1-t)b_\sigma+tp$. The map and its inverse are PL by starring the respective boundary triangulations. Apply this consecutively to the cells over $P\times I$, prescribing $u_0,v_0$ on the final face and identity on the initial one. Extend first over the cells where the two maps have to agree, then over the others. This gives jointly PL paths $u_s,v_s$ preserving every fixed cell and agreeing on the required part. Consequently $v_s h u_s^{-1}$ connects $h$ to the base conjugate of $h'$. The same coning on base cells joins $\beta$ to identity with the boundary preserved setwise, and conjugation by this path completes surjectivity. For injectivity take a finite PL triangulation of a filling over $K$ and impose, in the same finite formula, that the boundary map equal the original $F$-PL map, whose affine pieces are known. Transfer supplies an exact filling over $F$. The argument with parameter an interval also detects equality of components. Translation settles the other basepoints.
\end{proof}

\section{Quantitative changes of parameter}
We use a spatial model over $F=\mathbb R_{\rm alg}$. A finite abstract simplicial complex has a barycentric realization and charts over this field. Any compact PL manifold over $R$ is PL isomorphic to the interpretation of its abstract PL model. Indeed its finite triangulation and its PL ball or half-ball links are finite PL data, transferable to $F$ by the vertex argument of Proposition~\ref{prop-pl-coefficients}. Fix maximum norms in this model. Call a bound standard when it is at most an ordinary positive integer.

\begin{lemma}[Regularizing a boundary-marked cube]\label{lem-standard-regularization}
Let $U$ be a definable cube of automorphisms of $N$, preserving the indicated marks. Suppose it is jointly PL over $F$ on the full parameter boundary. There are definable cubes $r,s$ with the same individual spatial marks and $U=sr^{-1}$, and a definable selfmap $g$ of the parameter cube fixing its boundary, such that $r\circ g$ and $s\circ g$ have standard forward parameter Lipschitz constants. The boundary values of $r,s$ are jointly PL over $F$. If $U$ is based on this boundary, both factors are based there. The notation $r\circ g$ means the family $p\mapsto r_{g(p)}$.
\end{lemma}
First factor the spatial maps using bounded coordinate variation and a piecewise-linear clock that preserves the given boundary. Then resolve the two tagged graph families together and use a relative finite join to obtain one parameter change with ordinary-integer bounds.

\begin{proof}
We recall the spatial regularization of \cite[Theorem 3.1]{metric}, spelling out the change needed for a nonconstant PL boundary. Represent $N$ by a union of coordinate faces $Q$ in a unit cube, adapted to every mark: for a triangulation with vertex set $V$, send each barycentre of a simplex to its characteristic vector in $I^V$ and extend affinely over chains. These images triangulate the faces on which some coordinate is one and the support lies in a simplex. On the parameter boundary extend $U^Q$ to a PL vector-valued map on the ambient cube by assigning values to vertices in a compatible triangulation over $F$. In the based case take identity there. Extend this and $U^Q$ on $Q\times P$ to the entire product with values in the cube: after making their union a full subcomplex, interpolate between a fixed cube point and the value at the normalized sum of the vertices in that subcomplex, with weight their total barycentric coefficient. At weight zero take the fixed point. This is continuous, definable, and equal to the prescription. Denote the extension by $E$.

Successively change each spatial coordinate of the vector map $(x,E(x,p))$. On a coordinate line write $V_b(t)$ for the sum of the scalar variations up to $t$, with remaining coordinates and parameter denoted by $b$. Uniform o-minimal monotonicity gives a finite bound $m$ for the number of monotonicity intervals. Each variation equals the maximum of the partition sum over $m$ pieces, allowing repetitions. Thus for $d$ components its change between profiles is at most $2dm$ times the uniform change in the vector; increments bound the vector displacement on the line. Put $A_b(t)=t+V_b(t)$, $d_b=A_b(1)$, and choose an ordinary integer $D>\max(3,1+dm)$. Normalize by the following continuous PL function on $0\le v\le d'\le D$, $d'\ge1$:
\[
 T(d',v)=\begin{cases}
 \min(v,1+(v-d')/3),&1\le d'\le3,\\
 \min(v/3,1+(v-d')/D),&3\le d'\le D.
 \end{cases}
\]
Its vertical slopes lie between $1/D$ and $1$, it maps $[0,d']$ onto $[0,1]$, and it is $1$-Lipschitz for the joint maximum norm. Change the coordinate by the inverse of $t\mapsto T(d_b,A_b(t))$. For profiles differing in a previously controlled coordinate by $\delta$ with bound $L$, the two normalized clocks differ uniformly by at most $2dmL\delta$. At the two inverse times for the same value, the difference in the second profile's raw clock is at most $2dmDL\delta$. Its variation controls the change in the vector along that line. The previous coordinate bound therefore becomes at most $(1+2dmD)L$, and the newly processed coordinate has bound $D$. Finitely many stages yield standard spatial bounds for both the resulting domain map $r$ and $s=Ur$, conjugated back from $Q$ by the fixed $F$-PL maps.

Each clock preserves all coordinate faces. On a pointwise-fixed face its free coordinate lines have vector $(x,x)$ and raw clock $3t$, and $T(3,3t)=t$. Induction gives pointwise fixing; the same applies on the based parameter boundary when specified. On a general parameter-boundary face the input was PL over $F$. The graph of its exact finite maximum defining variation is semilinear over $F$ by linear quantifier elimination, since the component functions are already piecewise affine and evaluated at partition variables. A continuous semilinear function is PL. Inverse clocks and compositions remain jointly PL over $F$ on these faces. The boundary maps therefore have standard spatial and parameter Lipschitz bounds.

Take the tagged union of the two compact graphs of $r_p,s_p$ in a fixed bounded standard box. It is Hausdorff-continuous, and its boundary family is Hausdorff-Lipschitz with standard constant. The compact resolution in \cite[Theorem 1.1]{metric} supplies a finite union of unit cubes projecting onto $P$ with standard constants for the projection and the pulled graph family. The relative step in \cite[Theorem 4.1]{metric} fixes the boundary literally. For clarity concerning its quantitative use: attach a separate copy of $\partial P$ as a tagged boundary chart. A finite fibrewise join of these charts has coordinates $(t_i,t_iz_i)$ with all $z_i$ bounded by a standard integer. If two join points have distance $\delta<1/(2a)$, with $a$ slots, one slot has $t_i\ge1/a$ and $t_i'>0$; the two corresponding $z_i$ differ by at most $a(1+\sup|z_i|)\delta$. Larger distances use the standard diameter. The relative join construction supplies a continuous cube map with affine boundary into this join. Its finite coordinate variations give a change of parameters with standard bounds, fixing its affine boundary. Consequently both the resulting base map $g$ and the graphs after $g$ satisfy standard bounds. The two tags may be compared separately, using their positive standard separation and a diameter bound for distant points. For a map with common spatial bound $K$, graph distance $\delta$ bounds its uniform forward difference from another such map by $(1+K)\delta$, by matching an input-output pair and using the spatial bound on the other input. This yields the asserted forward parameter estimates.
\end{proof}

\section{Marked balls for finitely many supports}
We give the geometric finiteness argument which lets the support of a deformed family be handled simultaneously on all closed faces of the parameter. Double $B$ along its boundary when this is nonempty, and double the interval along its endpoints. This produces the closed PL manifold $X=(\operatorname{double}B)\times S^1$, taking $B$ itself for the first factor if it was closed. Mark the two interval seams, the base seam when present, and the closed halves on either side of each seam. A family on $N$ extends by reflection to a family on $X$ preserving these marks. The extensions coincide on each seam because the corresponding boundary is preserved and reflection fixes it pointwise; on the side and bottom marked pointwise the extended maps are identity. On the standard model the reflection changes a standard Lipschitz estimate by at most a standard factor.

An adapted ball is a compact PL ball given in a marking chart by a small coordinate cube. Locally the seams through the chart centre are coordinate hyperplanes; a chart avoiding a seam need not contain it. In particular the closed sectors of an adapted ball cut by its seams, and every intersection of these sectors, are PL balls. The local signs agree with the globally marked halves. By shrinking such a chart at any point we obtain balls of arbitrarily small diameter with that point in their interior.
\begin{lemma}[Nested balls for support stars]\label{lem-marked-engulf}
For each ordinary integer $k\ge1$, the standard marked manifold $X$ has a finite triangulation, with arbitrarily fine prescribed initial mesh, and the following simultaneous choices. For each set $S$ of at most $k$ of its closed vertex stars there is a configuration $\mathcal B(S)$ of pairwise disjoint adapted PL balls with their interiors covering those stars. For $T\subsetneq S$, every ball for $T$ is contained in the interior of a ball for $S$. The empty configuration can be used for $S=\varnothing$. All the choices admit finite PL descriptions over $F$, with standard bounds on their coefficients.
\end{lemma}
This is the marked finite form of the small-ball separation method in \cite[Proposition~57, pp.~89--90]{Mnev}. Choose all buffers for the finite subset recursion before making the initial stars sufficiently small, so touching supports can be merged while strict nesting remains available on faces.

\begin{proof}
First work on the compact real realization. For any $a>0$ there is $b>0$ such that every nonempty subset of diameter less than $b$ lies in the interior of an adapted ball of diameter less than $a$. Apply the Lebesgue number lemma to the cover by interiors of adapted balls of diameter less than $a$. For a fixed integer $N$ the following variant holds. For a given $a$ there is a $b_N>0$ such that $N$ or fewer nonempty compact sets of diameter less than $b_N$ may be enclosed, each strictly, in a disjoint configuration of at most $N$ balls of diameter less than $a$. To see this, choose successive diameter thresholds backwards so that a set of diameter at most twice one threshold fits in a ball smaller than the next. First enclose each input separately in a ball below the first threshold, using the preceding Lebesgue number. If two of the balls touch, replace them by a ball strictly enclosing both. At each replacement the maximal diameter advances at most one threshold and the number of balls decreases by one. After at most $N-1$ replacements the remaining closed balls are disjoint.

Induct on $|S|$. At rank $j$ the inputs are the stars in $S$ together with all balls at all proper subsets of $S$. The input count is bounded by an integer depending only on $j$: one may take $M_0=0$ and $M_j=j+\sum_{i<j}\binom{j}{i}M_i$. The disjoint enclosure just proved returns at most $M_j$ balls. Choose admissible input diameters in reverse order from rank $k$ down to rank one, making them decreasing as the rank decreases. Take the initial triangulation fine enough that every closed star is smaller than all required thresholds. Then the enclosure construction applies at all ranks, gives strict nesting, and requires no bound involving the final number of stars in the triangulation.

The starting model and its markings have finite triangulations over $F$; successive barycentric subdivision achieves the required real mesh. There are finitely many sets $S$ in this fixed subdivision. Encode the selected ball complexes and their charts onto cubes, with the finitely many coordinate-wall cuts and sector incidences, by their abstract PL isomorphisms and vertex coordinates on finite subdivisions. A functional PL map, a disjointness condition or a strict interior containment is a first-order finite ordered-field condition on these data; for interior use the marked polyhedral boundary and the ambient closed ball. The simultaneous solution over $\mathbb R$ therefore has a solution over $F$. It supplies the same marked ball and containment properties over $R$. This last passage concerns only the fixed finite geometry, with no definable family or its coefficients being transferred.
\end{proof}

\section{Fragmentation with fixed parameters}\label{sec-fragmentation}
The prefixes below include their last vertex.\footnote{The printed vertex rule in the proof of Mn\"ev's Lemma~11 \cite[p.~86]{Mnev} uses a strict prefix. With the prescribed constant block endpoints, its last jump can then be nonzero at the last two vertices, so it need not be supported in one open vertex star. The inclusive prefix has successive increments $\lambda_i/m$, including the last one, and supplies the required endpoints. This is an indexing adjustment to the construction; its conclusion is unchanged.}
Here a parameter cube may have any finite dimension. We use the term spatial cell for a closed ball of a finite regular ball complex, whose boundary is a union of lower-dimensional cells.
\begin{lemma}[A finite prism decomposition]\label{lem-def-prisms}
Let $V_p$ be a definable family of homeomorphisms of the marked double $X$ over $P=I^k$, preserving the marks, and suppose its forward parameter Lipschitz constant is standard. There is a definable deformation through such marked homeomorphisms ending at $H$ and a triangulation of $P$ with the following property. For each closed simplex $\sigma$, there is a PL ball complex on $X$ respecting the marks, refining the complexes of cofaces, such that each spatial cell $C$ has $H_p^{-1}(C)$ independent of $p\in\sigma$. The deformation preserves pointwise spatial marks. If the original parameter boundary is jointly PL, its entire boundary track is jointly PL. A boundary on which the family is the identity stays the identity.
\end{lemma}
The time functions split motion into bands supported in single stars. A fixed-point equation performs that splitting without changing the parameter projection; nested enclosures then turn the closed bands into product prisms on every face.

\begin{proof}
For $k=0$ take the undeformed family and any adapted triangulation. Otherwise take the triangulation of Lemma~\ref{lem-marked-engulf}. Number its $v$ vertices and let $\lambda_i$ be the barycentric functions. The finite list of Hudson functions, as in \cite[\S12, pp.~84--86]{Mnev}, consists of
\[
 f^{av+i}(y)=\frac{a+\sum_{s=1}^i\lambda_s(y)}{m},
 \quad 0\le a<m,\quad 0\le i\le v.
\]
Write $f^0,\ldots,f^{J}$, where $J=mv$ and duplicate block endpoints are counted once. The list is nondecreasing from zero to one. Each step varies on one closed star. Take the ordinary integer $m$ so large that a common spatial Lipschitz bound $c$ for the $f^j$ satisfies $c L<1$, where $L$ is the given parameter bound. This is possible since on the fixed $F$-model $\sum_i\operatorname{Lip}(\lambda_i)$ is standard and the bound is divided by $m$.

For deformation variable $u\in I$ put $T_u=1+2Ju$ and $D_0=1+2J$. Use the jointly PL functions
\[
 R(y,q,u)=\min_{0\le j\le J}\max\{f^j(y),q-2ju\},\qquad
 A(u,s)=\max\{s,D_0(s-1)+T_u\}.
\]
For $0\le q\le T_u$ the first function has values in $I$, endpoint values $0,1$ and spatial Lipschitz bound $c$. The second is a strictly increasing bijection $I\to[0,T_u]$ with $A(0,s)=s$ and $A(1,s)=D_0s$. For each $(x,p,u)$ solve the $k$ equations
\[
 t_i=R\big(V_t(x),A(u,p_i),u\big).
\]
The right side is a selfmap of $I^k$ with contraction bound $cL<1$. A definable continuous contraction $T$ on a closed bounded cube over $R$ has a unique fixed point: minimize $\|T(t)-t\|$ and apply $T$ once if that minimum were positive. Two such fixed points differ by at most $(1-cL)^{-1}$ times the uniform distance between the two operators. Thus the solution and its dependence on $(x,p,u)$ are definable and continuous. Set $H_{p,u}(x)=V_t(x)$. Its inverse has explicit formula
\[
 H_{p,u}^{-1}(y)=V^{-1}_{(R(y,A(u,p_i),u))_i}(y).
\]
This proves the assertions about marks and parameter-boundary values. Indeed an endpoint coordinate in $p$ forces the same endpoint in $t$. On a boundary where the inverse of $V$ is jointly PL, its composition with this finite PL formula is jointly PL; the inverse of the resulting total PL homeomorphism gives the forward boundary track. At $u=0$ one obtains $V$.

At $u=1$, on $2j\le q\le2j+1$, $0\le j<J$, the first function is $\min\{f^{j+1}(y),\max(f^j(y),q-2j)\}$. On the intervening closed plateaus it is independent of $q$, including the final plateau. Subdivide each coordinate of $P$ at these band endpoints divided by $D_0$, then triangulate all product boxes compatibly. For a closed simplex $\sigma$ a coordinate is active if its projection has positive length in one moving band. Label it with that band's star and let $S_\sigma$ be the set of all these labels. Then $|S_\sigma|\le k$, and $S_\tau\subseteq S_\sigma$ on every face $\tau$. Outside the union of these stars the inverse formula is pointwise constant on $\sigma$. A constant coordinate, even in the interior of a band, causes no variation.

Use the balls $\mathcal B(S_\sigma)$ of Lemma~\ref{lem-marked-engulf}. For fixed $p,q\in\sigma$ the map $H_{q,1}H_{p,1}^{-1}$ fixes every point outside the interiors of the balls, including their boundaries, since all the supporting stars are strictly inside them. It preserves every ball (its complement is fixed outside disjoint interiors and its boundary is fixed), and all the marked sectors therein. In particular $H_{p,1}^{-1}$ has a constant inverse-image set on each such sector, although it can vary on individual interior points.

Construct spatial decompositions in decreasing order of dimension of the base simplices. For a given $\sigma$ retain the interior of each ball cut only by its marked hyperplanes, forming one cell for each sector of each dimension away from the outer sphere. On the complement of the open balls and on their outer spheres, take a common finite PL triangulation compatible with the marks, the boundaries of these sectors and all cells previously chosen for cofaces. Those outside cells have pointwise constant inverse images. This construction refines every coface complex: when labels strictly decrease, each new ball lies in the interior of a unique old ball and only the global marked hyperplanes separate old cells there. When the labels coincide the balls are the same, with identical interior sectors; refinements of the outer sphere do not subdivide the interior. Every retained closed sector is a PL ball with boundary a union of the stated cells. Thus over each closed $\sigma$ the target prism for $C$ is literally $C\times\sigma$ and its inverse image has the form $D_C^\sigma\times\sigma$, with $D_C^\sigma$ a definable ball. On a proper base face these spatial cells can be subdivided. Their union still covers the full product boundary, and every cell there has smaller total dimension.
\end{proof}

\section{Straightening on the product cells}
\begin{proposition}[Based representatives and relative fillings]\label{prop-def-straighten}
A marked definable cube with standard forward parameter Lipschitz bound and with identity parameter boundary is based definably homotopic to a jointly PL cube. If its parameter boundary is jointly PL, it has a jointly PL filling of that original boundary. Both assertions preserve the pointwise spatial marks.
\end{proposition}
Triangulate all source cells simultaneously while preserving a common target triangulation. The remaining extensions use the product-ball coning argument of \cite[Lemma~3, proof on pp.~24--27]{Mnev}, with the original boundary map prescribed on the entire boundary of each product cell.

\begin{proof}
Use the prisms of Lemma~\ref{lem-def-prisms} on the double. The finite list of target spatial cells is PL. Boundary source spatial cells are already PL when the boundary is prescribed PL: each is the inverse image of a PL cell under a single boundary slice which is PL. Choose one PL triangulation $Q$ refining all these PL cells and spatial marks. Apply Shiota's Theorem~2.2(1)--(2) \cite[p.~6]{Shiota} to the constant scalar function on this triangulated $X$, marking all the compact definable source cells. It gives a definable isotopy from identity to $\phi$, preserving $Q$ cellwise throughout, such that every $\phi^{-1}D_C^\sigma$ is a polyhedron. In particular $\phi$ preserves every target cell and every parameter-boundary source cell setwise. Each converted source cell is a PL ball by Shiota's marked Hauptvermutung \cite[Theorem~2.1, p.~5]{Shiota} applied to its definable identification as a pair with boundary with the target ball pair. Consequently $\phi^{-1}H\phi$ has a PL spatial cell correspondence over the original parameter simplex. Conjugating along the isotopy from identity to $\phi$ keeps all pointwise spatial marks fixed.

For completeness, a definable fibre-preserving homeomorphism that takes the cells of a finite product-prism decomposition to themselves is isotopic over the same base to the identity, preserving these cells. On a protected subcomplex where it already equals identity the isotopy stays identity. Use induction on total cell dimension. On a prism $C\times\sigma$ extend the previously assigned boundary homotopies, the given map at time zero and identity at time one. In fixed PL coordinates $C$ is a convex ball. The prescribed map on the full boundary of $C\times\sigma\times I$ is a definable homeomorphism over $\sigma\times I$. Cone it to the identity on a single interior centre of that full product cell. Convex radial coordinates are continuous and definable (including continuity at the centre since the compact boundary is bounded). The inverse uses the inverse boundary map. Projection is preserved by linear interpolation of the base coordinates. Faces subdivided in a lower parameter simplex are already filled. For a zero-dimensional total cell the assertion is immediate. This proves the stated relative isotopy.

We now construct a jointly PL family $G$ giving the same product-prism correspondence as the conjugated family. On the pointwise-fixed spatial marks prescribe identity. Their source and target cells agree since $H$ fixes those marks and $\phi$ preserves all the target cells. On the parameter boundary prescribe the \emph{original} terminal boundary map $H|_{\partial P}$, which is PL by Lemma~\ref{lem-def-prisms}. Its cells there are unchanged by $\phi$, so this map has exactly the required correspondence; it need not commute with $\phi$ on individual points. Proceed in increasing total cell dimension. On the entire boundary of each remaining $D\times\sigma$ a compatible PL map into the boundary of $C\times\sigma$ is given. In spatial PL coordinates identify $D,C$ with convex balls and cone the boundary map from their two centres, using the same barycentre in $\sigma$. This is a jointly PL homeomorphism, as is seen by starring subdivisions of the boundary. It is over $\sigma$. Finite pasting produces $G$.

For based representatives, the terminal conjugate and $G$ both have identity parameter boundary, so $G^{-1}\phi^{-1}H\phi$ is cell-preserving and can be isotoped to identity rel the fixed data, as just proved. Concatenate the original deformation, the conjugation isotopy and this last isotopy. Restrict from the double to the original marked half. For a nonconstant PL boundary we only require a filling. Place $G$ in a smaller affine copy of the cube; attach the reversed PL boundary track of Lemma~\ref{lem-def-prisms} along a PL collar between that cube and the original boundary. A collar with the prescribed affine inner-end identification is obtained by triangulating the prisms between corresponding faces of homothetic cubes. This restores the original boundary exactly; all fixed spatial marks persist.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-def-pl-comparison}]
For a based definable representative use Lemma~\ref{lem-standard-regularization} and the based part of Proposition~\ref{prop-def-straighten} on its two factors after precomposition with $g$. Their quotient is homotopic to $U\circ g$, hence to $U$ by the straight homotopy from $g$ to identity in the parameter cube. In degree zero no change of parameter is needed. The straightening proposition applies to any single definable concordance by taking an empty support list. Thus comparison is surjective, including on components.

Suppose a jointly PL representative bounds through definable concordances. By Proposition~\ref{prop-pl-coefficients}, change it through a based jointly PL homotopy to a representative over $F$. Concatenation with the definable filling gives a cube whose boundary is jointly $F$-PL, the identity on all faces except the prescribed one. For a path between two degree-zero representatives first do this for both endpoints. By Lemma~\ref{lem-standard-regularization} both factors after $g$ have standard forward bounds and PL boundary; apply the filling part of Proposition~\ref{prop-def-straighten} to each. Taking their quotient fills the exact $F$-PL boundary. Concatenating the original PL homotopies gives the required PL filling over $R$. Simplicial group translation proves the result on every component. For coefficient extensions in the semialgebraic category, the square comparing PL with semialgebraic concordances commutes by interpretation of finite formulas. The PL coefficient map and both vertical comparisons are weak equivalences, so the remaining map is one as well. Finite abstract models descend to $F$ as above.
\end{proof}

\section{Why a linear parameter mesh does not suffice}
The following based family isolates the need to change the parameters before choosing a finite mesh.

\begin{example}[An infinitesimally thin parameter strip]\label{ex-pl-strip}
Over a non-Archimedean real closed field there is a semialgebraic family $F_p:I\to I$ on the triangle $P=\{(u,v):0\le v\le u\le1\}$, equal to the identity on $\partial P$ and nullhomotopic relative to $\partial P$ through interval homeomorphisms fixing both endpoints. In every finite linear triangulation of $P$, some simplex contains $p,q$ with $\|F_p-F_q\|_\infty\ge1/16$. This is a concordance family for $B$ a point.
\end{example}
\begin{proof}
Choose a positive infinitesimal $e$. For $p=(u,v)$, set
\[
 a=\min(1,\max(0,(v-u^2)/e)),\qquad
 b=\min(1,12v,12(1-u),12(u-v)).
\]
Put $F_p(x)=x+\tfrac12 ab\,x(1-x)$. Replacing $ab$ by $(1-s)ab$ for $0\le s\le1$ contracts $F$ to the identity. Each resulting polynomial fixes both endpoints and has derivative at least $1/2$ on $I$. Its inverse varies continuously with $(p,s)$ by this uniform lower bound, and is semialgebraic by its graph. On $\partial P$ the factor $b$ vanishes.

Let the mesh have $N$ triangles. Take $N+1$ points $q_w=(w,w^2+e/2)$ at equally spaced abscissae on $[1/3,2/3]$. All have $b=1$: their three boundary coordinates $v,1-u,u-v$ are at least $1/9,1/3,2/9-e/2$, respectively. The region $b=1$ is convex. Assign each point to a closed triangle containing it. Two assigned to the same triangle have abscissae $w,z$ separated by at least $1/(3N)$. At their midpoint $(u,v)$ we have
\[
 v-u^2=e/2+(w-z)^2/4\ \ge\ e/2+1/(36N^2)>e .
\]
Thus $a=1$ there, while $a=1/2$ at $q_w$. Both parameters lie in the same triangle and have $b=1$. Evaluating their maps at $x=1/2$ gives the difference $1/16$.
\end{proof}
Consequently, a method requiring oscillation $<1/16$ on every simplex of a linear subdivision of the original parameters already fails for a based nullhomotopic family. The contraction above supplies its PL representative, and Lemma~\ref{lem-standard-regularization} permits a change of parameters.

The closed-band construction permits touching supports: their enclosures are merged, and the resulting configurations are nested on faces. A prescription by disjoint balls each containing just one touching support would not suffice. The theorem concerns finite simplicial families; it does not assert a continuous straightening operation on the space of all definable families or a comparison with unrestricted topological homeomorphism groups over arbitrary fields.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, found and proved the results and wrote the first version; separate instances of the same model checked it and, in an audit run of 9--10~December 2026, revised the text, added the source locators and the short accounts of the proofs, and found the slip in Mn\"ev's proof of Lemma~11 noted in Section~\ref{sec-fragmentation}. Gemini~4 Neon (Google) at extra high effort proofread the revision. Claude Opus~5.5 (Anthropic) at effort max read the paper line by line on 15~December 2026, checked every step of the proofs by hand, opened the cited statements of Shiota, Mn\"ev and the companion paper, checked that slip on Mn\"ev's p.~86, reran the finite controls, and wrote the title, the abstract and this paragraph. The finite controls (\texttt{verify\_pl\_grid.py}, exact rational arithmetic) are in the \href{https://github.com/KokunoYumeto/shapes-and-stratifications-workbench}{workbench}. No human has checked this paper, and none of it is formalized. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\begingroup\small\raggedright\endgroup
\end{document}